%% file: main.tex
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.30in,height=9.10in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,microtype}
\usepackage{tikz,fancyhdr,xcolor}
\usepackage[bookmarksnumbered,colorlinks=true,linkcolor=blue!47!black,citecolor=green!34!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={A Triple-Logarithmic Competitive Bound for Greedy BST},pdfauthor={Jiacheng Shi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\rot}{\opt_{\mathrm{rot}}}

\newcommand{\calR}{\mathcal R}
\newcommand{\calM}{\mathcal M}

\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\tw}{\mathsf T}
\newcommand{\bits}{\operatorname{bits}}

\newcommand{\repo}{https://github.com/shijc25/greedy-bst-triple-log}
\newcommand{\source}[3]{\href{\repo/blob/v1.0.0/Greedy/#1.lean\#L#2}{\texttt{#3}}}
\allowdisplaybreaks[2]\emergencystretch=1.3em
\title{\bfseries A Triple-Logarithmic Competitive Bound\\ for Greedy BST}
\author{Jiacheng Shi}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that the Greedy binary search tree has cost
$O(n-k+\opt(X)(1+\log\log\log k))$ on any sequence $X$ of successful searches
that requests $k$ distinct keys out of $n$. Logarithms are truncated for small
arguments. Greedy starts in an arbitrary prescribed tree and the offline
optimum chooses its initial tree. This improves the double-logarithmic
competitive bound of Lewenstein for Greedy.

We group touches by the first visit to a key during the lifetime of a
subtree of the offline comparison tree. We count these visits in two
ways. Visits that can be compared at a common time give a forbidden
alternation. For the remaining touches we compare the dyadic scales of two
time intervals and count the positive differences of their ranks by a
splitting argument. The costs of the two counts add.
The proof in Lean includes the geometric estimate and a single online
realization with bounds on connected rearrangements, searches and
rotations, and pointer instructions.
\end{abstract}
\input{sections/introduction}
\input{sections/model}
\input{sections/intervals}
\input{sections/board}
\input{sections/alternation}
\input{sections/visits}
\input{sections/scales}
\input{sections/assembly}
\input{sections/online}
\clearpage{\small\input{sections/references}}
\clearpage\appendix
\input{sections/formal}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}

Suppose that a search in a binary search tree is followed by a rearrangement
of the part of the tree visited by the search. How much would one gain by
knowing the next search? What if one knew the entire sequence? The dynamic
optimality conjecture of Sleator and Tarjan~\cite{ST} asserts, for splay
trees, that the second advantage is bounded by a constant factor. Another
candidate for dynamic optimality is Greedy, introduced by
Lucas~\cite{Lucas} and Munro~\cite{Munro}. In its original description,
Greedy uses the future to choose the new tree. In the geometric formulation
of Demaine, Harmon, Iacono, Kane and P\v{a}tra\c{s}cu~\cite{geometry}, a row
can be generated using only the past and the current request.

There is a particularly simple way to generate a row. Write the time of
the last touch above each key. Starting at the requested key, scan left
and right, marking every strict record. Replace the times of all marked
keys by the current time. The question we address is how many marks this
procedure can make compared with a tree that knows the future.

Fox~\cite{Fox} proved an access lemma for Greedy. A more recent
line of work compares Greedy directly with an optimal execution.
Guo, Pettie, Skora and Wan~\cite{GPSW} gave the first sublogarithmic
competitive bound for Greedy, $2^{O(\sqrt{\log\log n})}$. Their proof
compares the cost of Greedy at different scales with Wilber's interleave lower
bound~\cite{Wilber}. Lewenstein~\cite{Lew} proved an $O(\log\log n)$ bound by following
the history of a comparison tree. He also showed that one can replace $n$
in this factor by the number of distinct keys requested. We obtain a
further logarithmic improvement in the factor for the same record rule.

\subsection{Results}
Write $m=|X|$ and $k=|\{x:x\in X\}|$. All logarithms are to base two. Put
$\ell(0)=0$, $\ell(s)=\lfloor\log s\rfloor$ for positive integers $s$, and
\[
 L_2(s)=1+\ell(\ell(s)),\qquad L_3(s)=1+\ell(L_2(s)).
\]
In particular $L_3(0)=L_3(1)=1$. Let $G(T_0,X)$ count marks, including
the requests, with the initialization specified in Section~\ref{sec:model}.
Let $\opt(X)$ be the minimum total number of exposed keys in an offline
execution, where both the initial tree and the rearrangements are free
to depend on $X$.

\begin{theorem}\label{thm:main}
For every binary search tree $T_0$ on $n$ keys and every finite sequence
$X$ of successful searches,
\[
 G(T_0,X)+m\ \le\ n-k+K\opt(X)L_3(k),
 \qquad K=6\,928\,826\,520\,000\,000\,000.
\]
\end{theorem}

There is no restriction on repetitions or on the relative sizes of $m$
and $n$. In particular the additive term disappears when every key is
requested. At the other extreme, a single search can cost $n$ in the
prescribed tree and one in the offline tree. The dependence on the initial
tree in Theorem~\ref{thm:main} can be kept in the more precise form of
Lemma~\ref{lem:startup}.

For $C\ge0$ write $B(C)=n-k+KC L_3(k)$. Let $\rot(X)$ be the minimum cost over
all initial trees and executions charging one per key on a search path
and one per single rotation. Rotations may use arbitrary edges. The three estimates below concern one online policy.

\begin{theorem}\label{thm:online}
For every $T_0$ there is a realization of Greedy starting at $T_0$ such
that, simultaneously for every input prefix $X$, the costs satisfy
\begin{align*}
 A(X)+51m &\le 51B(\opt(X)) &&\text{(connected exposures)},\\
 R(X)+103m &\le 102B(\rot(X)) &&\text{(searches and rotations)},\\
 P(X)+415m &\le 408B(\opt(X)) &&\text{(pointer instructions)} .
\end{align*}
The pointer program visits the requested keys in order, ends at the root
of the policy's tree, and extends its previous program on each new request.
All four estimates hold with $L_3(n)$ in place of $L_3(k)$.
\end{theorem}

The instruction set and the cost of a rearrangement matter here. In
particular, the pointer count charges for moving in the tree, rotating
and visiting. It does not charge for computing which instructions to issue.
Section~\ref{sec:online} gives the simulation. The large absolute constants
serve to specify a finite bound, including the range in which an iterated
logarithm is small.

\subsection{Where the third logarithm comes from}

A long scan by itself says little about the offline cost. For instance,
the offline tree may have left a whole interval of keys untouched for
many searches while Greedy repeatedly enters it from the outside. It is
useful to retain two orders on such a scan. One is the order of the keys.
The other is the order in which Greedy first entered their columns during
the lifetime of the interval. The time at which a column was first entered
can be much earlier than its last touch. We will bound the number of first visits
and then bound how often the scans can reuse them.

Our comparison objects are persistent key intervals, called cells.
A large cell can contain many smaller cells. During their common lifetime
none of the requests can lie inside a nonsingleton cell. There are two
ways to make use of this fact.
\begin{itemize}
\item At a fixed time one can read scans as the letters of a blocked
sequence, with first visits as blocks. A sufficiently long alternation
would put a request in an interval screened by an earlier record.
We use a bound in which the coefficient of the number of letters is
absolute. This allows us to apply it even when the number of scans in
the estimate is itself an unknown.
\item For the scans that cannot all be read at a fixed time, we use
differences of ranks. A second binary decomposition of the two scales
gives ranks capped at $O(\log\log n)$.
Two previous contributions have to fit in a later one. A splitting
lemma bounds the number of positive contributions by a linear error
term times the logarithm of the cap. A further argument is needed when
the difference vanishes. In this argument it is the number of
\emph{changes} between zero and positive that matters.
\end{itemize}
In particular we do not pay the sequence bound once for every value of
the rank. The resulting estimate on an alphabet of size $N$ is
$O((1+(\log^*N)^2+\log\log\log N)\opt(X))$ after compression.
We give the finite inequality in Section~\ref{sec:assembly}.

\paragraph{Relation to previous work.}
Tango trees~\cite{Tango} achieve a double-logarithmic bound by maintaining
preferred paths. For splay trees, Chmel et al.~\cite{Chmel} proved
an $O(\log\log n\cdot(\log\log\log n)^2)$ competitive bound.
A triple-logarithmic bound has also been announced for
the different algorithm Cha-Cha~\cite{Cha}. Here the set of marked keys
at every step is prescribed by Greedy. Our starting points are the
geometric formulation~\cite{geometry}, the comparison with persistent
parts of an offline tree and the alphabet reduction of
Lewenstein~\cite{Lew}. We use a binary decomposition of the offline
execution to bound the number of changes of cells.

Pettie~\cite{Pettie} used Davenport--Schinzel sequences to analyze
splay trees. Forbidden submatrices have also been used to bound
the cost of Greedy on pattern-avoiding sequences~\cite{Pattern,Matrix}.
For general BSTs, D\"urr et al.~\cite{OptimalPattern} recently obtained
a linear online bound for every fixed avoided permutation. Our input
sequence is arbitrary. Here we exclude a pattern in an auxiliary
matrix whose rows record scans and whose columns record first visits
in persistent intervals. Its exclusion follows from the placement of
requests in the comparison tree.

On the lower-bound side, Sadeh and Kaplan~\cite{SK} proved a ratio of
at least $2$ for GreedyFuture. In the model counting distinct keys
touched per search, Lewenstein~\cite{LewLower} raised the lower bound
for Greedy to $9/4$. Whether Greedy is constant-competitive remains open.

%% file: sections/model.tex
\section{The model and the effective alphabet}\label{sec:model}
Identify the keys with $0,\ldots,n-1$. A tree is valid if its inorder
traversal is this list. An \emph{exposure} selects a rooted connected set
of nodes, including the root. Exposing $c$ keys leaves $c+1$ holes in
inorder, including holes occupied by empty trees. To serve a request one
exposes a set containing the requested key and replaces the exposed tree
by any tree on the same keys, filling the holes with the same subtrees
in the same order. The charge is $c$. We take the minimum total charge
over all initial trees and all such executions to define $\opt(X)$.
In particular $k\le m\le\opt(X)$.

\paragraph{The record rule.}
Index the days by $0,\ldots,m-1$, with request $q_t$ on day $t$.
Let $[p,q]$ denote the closed interval with endpoints $p,q$ in either
order, and write $[p,q)=[p,q]\setminus\{q\}$ for a directed ray.
Initialize $h_0(y)=-\operatorname{depth}_{T_0}(y)$, with root depth zero.
The set of touches on day $t$ and the next heights are
\[
 R_t=\{y:\ \forall z\in[q_t,y),\ h_t(z)<h_t(y)\},\qquad
 h_{t+1}(y)=
 \begin{cases}t+1&y\in R_t,\\h_t(y)&y\notin R_t.\end{cases}
\]
We call $(t,y)$ with $y\in R_t$ a \emph{mark}. Thus
$G(T_0,X)=\sum_t|R_t|$. A positive height $f+1$ before day $t$
specifies a unique previous touch on day $f$. It is important to do
all comparisons before writing $t+1$. For example, if the heights
starting at the request are $2,1,5,5,7$, the records are at positions
$1,3,5$, counting from one. After the update positions $1$ and $3$
have equal height, so the former can screen the latter.

\begin{lemma}[Screening]\label{lem:screen}
If $(t,y)$ has previous day $f$, no key on $[q_t,y)$ is touched on
any day in $[f,t)$. If $l<r$ are consecutive touches on day $i$, and
$t>i$ is the first day with $l<q_t<r$, there is no touch in $(l,r)$
strictly between the two days. Both endpoints are touched on day $t$.
\end{lemma}
\begin{proof}
Any such touch in the first assertion would put height at least $f+1$
on the ray. In the second assertion, an exterior scan would have to
pass an endpoint of height at least $i+1$ to make the first interior
touch. All interior heights are at most $i$. This also proves the
assertion about day $t$.
\end{proof}

\subsection{Compressing unrequested intervals}
We recall the alphabet reduction of Lewenstein~\cite[Section 6]{Lew}
and keep the credit for the requested key on each row. Split the
alphabet into singleton requested keys and maximal nonempty intervals
of unrequested keys. Write $\pi$ for the quotient map, $N$ for the
number of parts and $\bar h$ for the vector of maxima over parts.
Thus $k\le N\le 2k+1$. Run the record rule on $\pi X$ from $\bar h_0$.
Write $\calM$ for its set of marks.

\begin{lemma}\label{lem:startup}
In a part, call a key visible if it is a strict record in that part
from at least one end. If $V_0$ is the set of initially visible keys,
then
\[
 G(T_0,X)+m\le |V_0|-N+2|\calM|\le n-k+2|\calM|.
\]
\end{lemma}
\begin{proof}
A scan hits a part exactly when the maximum there exceeds every
intervening maximum, including the starting singleton if different.
For the reverse implication take the first occurrence of the maximum
in the direction of the scan. A hit raises the maximum to the new
time. Consequently projection commutes with the update.

Write $V,V'$ for the visible sets before and after one update and
$U$ for the set of requested keys in the entire word. Every hit is in
$V$, and $V'\subseteq V$ since a key that was hidden cannot be hit
and its blockers do not decrease. In each hit part at most one hit
survives as a record from each end, since all hits in the part are
now tied. A hit in $U$ survives from both ends. Counting the two
directions separately gives
\[
 |R_t|+|R_t\cap U|+|V'|\le |V|+2|\pi R_t|.
\]
Sum over $t$, use $q_t\in R_t\cap U$, and retain at least one visible
key per part at the end.
\end{proof}

In what follows all rows and marks are on the compressed alphabet.
We use the original offline execution to construct intervals on this
alphabet. In particular we need no assertion about which initial tree
would realize $\bar h_0$ as its negative depths.

%% file: sections/intervals.tex
\section{Persistent intervals of a comparison tree}\label{sec:cells}
A cell $C$ consists of a key interval $K_C$, a nonempty lifetime
$I_C=[s_C,e_C]$ of consecutive days, and an integer rank. It is
\emph{live} on these days. Write $C>D$ if
\[
 K_C\supseteq K_D,\quad I_C\subseteq I_D,\quad
 \operatorname{rank}(C)>\operatorname{rank}(D).
\]
The two containments need not be strict. We use families with the
following properties.
\begin{enumerate}
\item Cells meeting in both coordinates are comparable or equal.
Every key has a singleton cell live throughout the execution.
\item A live nonsingleton contains no request of that day.
\item There are a set $\calR$ of root occurrences $(t,C)$ and a set
$\mathcal E$ of edges $(C,D)$, $C>D$. For each live $D$ on day $t$,
either $(t,D)\in\calR$ or some incoming edge has a live nonsingleton
parent.
\end{enumerate}
The distinction between a root occurrence and an edge is intentional.
An edge can be used on every day of the parent's lifetime. Set
$D_0=|\calR|+|\mathcal E|$.

\begin{lemma}\label{lem:forest}
If $m>0$, there is such a family on the compressed alphabet with
$|\calR|\le3\opt(X)$ and $|\mathcal E|\le84\opt(X)$.
\end{lemma}
\begin{proof}
Fix an optimal execution. Expand a tree $(l,x,r)$ into the ordered
binary concatenation $(l,(x,r))$, recursively, with the keys as
leaves. Exposing $c$ keys cuts $2c$ concatenations, leaving the $c$
singletons interspersed with the $c+1$ fringe trees. Use this forest
for the day. The post-exposure tree joins exactly the same forest.
Retain one representative per part of the quotient, delete the others,
and suppress empty and unary nodes. The requested leaf is retained as
a tree of its own. There are at most $2c+1\le3c$ roots.

For clarity, the following accounting also applies to a representation
in which a join changes up to nine nodes in either direction. Take as
objects the binary subtrees, identified by their full ordered shape and
leaf word. In consecutive forests an identical object persists. Each
maximal consecutive run of an object defines one cell, with the height
of the object as its rank. Containment of subtrees implies reverse
containment of their runs, since the entire larger subtree persists.
Two subtrees present on the same day with a common leaf are nested.
Leaves are permanent and the requested singleton lies in no nontrivial
subtree of the forest.

A full binary tree on $N$ leaves has fewer than $2N$ nodes. From one
forest to the next, charge new objects first to the joins into the
intermediate tree and then to the cuts out of it. Each of the two
operations occurs at most $2\opt(X)$ times in total, also allowing
the ends of the execution. This gives at most $2N+36\opt(X)\le
42\opt(X)$ runs, since $N\le2k+1\le3\opt(X)$. Each new internal
object creates two edges to the runs of its children. The simpler
suppression representation changes at most one node per join. The
formal construction uses the nine-node allowance to keep a separate
height bound on its representation. The estimate below does not
depend on that height.
\end{proof}

\subsection{Labeling the marks}

For $x=(t,z)$ put $t_x=t$ and $z_x=z$. Call a live cell covering $z$
\emph{eligible} if it has been live since the previous touch of $z$.
If there is no previous touch, allow only the permanent singleton.
The highest eligible cell $P_x$ is unique. For each side of a row, read
the marks outwards, starting at the request. Give $x$ the label $A_x=P_y$
of the first mark $y$ up to and including $x$ with $z_x\in K_{P_y}$.
The strict increase of the old heights implies that $A_x$ is eligible.
Moreover,
\begin{equation}\label{eq:fill}
 z_y\in[q_{t_x},z_x),\quad z_x\in K_{A_y},\quad t_y=t_x
 \quad\Longrightarrow\quad A_x=A_y .
\end{equation}
Indeed an earlier choice for $x$ would also cover $y$. Thus all marks
with a given label on a day form a contiguous group. A nonsingleton
group lies on one side of the request. Let $B$ be the number of nonempty
groups, counted over all days.

\begin{lemma}\label{lem:groups}
$B\le N+2|\calR|+4|\mathcal E|$.
\end{lemma}
\begin{proof}
It suffices to count pairs $(t,C)$ with $P_x=C$ for at least one mark of
the row. There are at most $N$ pairs witnessed by a first touch and
$|\calR|$ root occurrences. For any remaining pair choose a witness $x$
and a live parent $D$ of $C$. Let $z,w$ be the consecutive touches just
outside and just inside $C$ on entry. They exist since $q_t$ lies outside
$D$. With $h=h_t(z)$ we have
\[
 h<h_t(z_x)<s_D+1,\qquad s_C+1\le h_t(z_x).
\]
The upper bound follows from the maximality of $C$.

First suppose $h<s_C+1$. Charge $(D,C)$ and the direction of entry.
This charge cannot occur twice. For entry from the left, suppose two
witnesses have keys $v,v'$ in chronological order. If $v\le v'$, the
earlier touch lies between the later request and $v'$ (possibly at $v'$)
and is too recent. If $v'<v$, the earlier row already had height at least
$s_C+1$ at $v'$ unless $v'$ was updated in the meantime. Such an update
would itself be too recent. Hence the earlier entry had to encounter
a record of height at least $s_C+1$ by $v'$, inside $C$. This again
precludes the later witness. The other direction is symmetric.

Now $h\ge s_C+1$. Climb from $C$ while the live parent excludes $z$.
The same $z,w$ remain the entry pair. Stop at a root or at a child $E$
whose live parent $F$ contains $z$. In the latter case $h<s_F+1$ by
maximality of the original choice. Charge the root occurrence or the
edge $(F,E)$ with the direction of entry. Two entries on the same side
at this edge are impossible since the first outside touch in $F$ would
force the second outside record to have height at least $s_F+1$.
The terminal cell and day determine the entry pair. In turn $C$ is the
highest live cell covering $w$ with birth stamp at most $h$.
Indeed a higher one would meet $C$, contain it, and qualify for $x$.
This proves injectivity, giving another $|\calR|+2|\mathcal E|$ charges.
\end{proof}

%% file: sections/board.tex
\section{Two predecessors of a mark}\label{sec:board}

Order each group by increasing distance from the request.
Let $Sx$ be the mark immediately preceding $x$ in this order. Let $Tx$ be the preceding mark
in its column. Each is a partial injection. Extend them to permutations
of $\calM$ by matching unused arguments with unused values. We will
only interpret the arrows geometrically where the corresponding
predecessors exist. Write
\[
 t=t_x,\qquad f_x=t_{Tx},\qquad d_x=t_{T^2x},\qquad g_x=t_{TSx}.
\]
A group interior consists of its marks other than the two extreme keys.

\begin{lemma}\label{lem:board}
There is a set $U\subseteq\calM$, with $b=|\calM\setminus U|\le26B$,
such that for $x\in U$ both predecessors, $TSx$ and $T^2x$ are genuine,
and
\begin{equation}\label{eq:split}
 A_{TSx}\ \ge\ A_{T^2x}\ >\ A_{Tx}\ >\ A_x=A_{Sx},
 \qquad g_x\le d_x<f_x<t_x.
\end{equation}
The two keys $z_{Sx},z_x$ were both touched on day $g_x$.
The symbol $\ge$ includes equality of cells.
\end{lemma}

To see the use of the lemma, take any nonnegative function $r$ on
cells, nondecreasing towards ancestors. With $v(x)=(r(A_{Tx})-
r(A_x))_+$, we get for every $x\in U$
\begin{equation}\label{eq:fork}
 v(Sx)\ge v(x)+v(Tx).
\end{equation}
The two summands are differences on consecutive portions of a chain.
The inequality need not be true if one merely orders the heights seen
in row $t_x$. The following argument obtains the chain by going back
to the gaps containing the request.

\subsection{Gaps with a common target}
For consecutive keys $l<r$ of $R_i$, give $(l,r)$ target $t$ if $t$
is the first later day with request strictly between them. For fixed
$t$ there is at most one such gap per day. Order these gaps by source
day. By Lemma~\ref{lem:screen} they increase by inclusion, since neither
endpoint of a later gap can be strictly in an earlier gap.

\begin{lemma}\label{lem:previous}
Let $i<j$ be consecutive sources for target $t$. Orient the gap of $j$
from its endpoint $y$ nearer $q_j$ to its farther endpoint $z$.
The preceding touch of $y$ was on day $i$ and $z\in R_i$.
\end{lemma}
\begin{proof}
Suppose $q_j\le y<z$. The earlier gap lies in $[y,z]$. Thus
$h_j(y)\ge i+1$, for otherwise the earlier left endpoint would force
another record before $z$. Put $h_j(y)=a+1$. Then
$h_j(z)>a+1$ and all heights on $[y,z)$ are at most $a+1$.
We claim that $z$ too was touched on day $a$. Otherwise at its first
subsequent touch before $j$, its height is at most $a$. From the left
it is screened by $y$ or by the fact that the request in $[y,z)$
would itself have been refreshed after $a$. From the right, a scan
reaching $z$ must continue to a record of height at least $a+1$
by $y$, also impossible. This proves the claim. The reflected argument
applies to entry from the other side.

If $a>i$, the request $q_t$ has not been touched on day $a$, by
screening in the first gap. Bracket it by consecutive touches of
day $a$ between $y$ and $z$. There is no request between those
touches before $t$, since no interior key of $[y,z]$ was refreshed
between $a$ and $j$, and the gap of $j$ lasts to $t$. This gives
an intervening source. Hence $a=i$.
\end{proof}

The argument for the common touch in this proof uses only adjacency
on one scan and a positive old height at its nearer endpoint. Applied
to $Sx,x$ it gives $z_x\in R_{g_x}$ and hence $g_x\le d_x$ whenever
all four dates exist.

\subsection{Cuts in the list of gaps}
Call $(t,i)$ a cut in any of the following three cases.
\begin{enumerate}
\item The gap of $i$ targeting $t$ has endpoints in different groups.
\item A gap targeting $t$ has endpoints in one group and its nearer
endpoint has preceding day $i$, on which it is not a group interior.
\item The mark farthest from the request in a group of day $t$ has
preceding day $i$.
\end{enumerate}
The three counts are at most $B,2B,B$, respectively. For the first
use the group whose rightmost key is the left endpoint of the gap. For the second
use the group extremity on day $i$. Its next touch determines the row,
the next outward mark and hence the target. For the third use the
group on day $t$.

\begin{lemma}\label{lem:descent}
Suppose the gaps of sources $i<j$ with target $t$ each have both
endpoints in one group, of labels $D,C$ respectively. If there is no
cut $(t,h)$ for $i\le h<j$, then $D>C$. For consecutive sources the
nearer endpoint of the gap of $j$ has label $D$ on day $i$.
\end{lemma}
\begin{proof}
It suffices to prove the two assertions for consecutive sources.
Every intervening gap is in one group by the first cut rule. Write
$y$ for the nearer endpoint at $j$ and $J$ for its label at $i$.
By Lemma~\ref{lem:previous} and the second cut rule the earlier mark
is a group interior. In general, if the preceding touch of a key is
a group interior and the current label is nonsingleton, the preceding
label is strictly higher. Otherwise the current cell contains both
neighbors of the preceding mark and excludes today's request, so one
of the neighbors screens the key. Thus $J>C$.

If $K_D$ contains $y$, then $D=J$ by~\eqref{eq:fill}: the two groups
cover each other's relevant marks since $K_J$ contains $K_C$, hence
the earlier gap. Otherwise $C$ is live at $i$ and extends outside
$D$, so $C>D$. In particular $D$ is live at $j$. On day $t$ take
the last touch $w$ still in $K_D$ in the direction of $y$ from $q_t$.
Its preceding day is at least $i$, since the corresponding endpoint of
the first gap is touched at $t$. It is less than $j$ since $w$ lies
strictly inside the second gap. If the group of $w$ continued beyond
$K_D$, its label would meet $D$ on that preceding day and extend
outside $D$. It would contain $q_t$ while live at $t$, a contradiction.
Thus $w$ gives a cut of the third kind.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:board}]
Make a first selection by requiring $Sx$ to exist, both preceding
marks $TSx,Tx$ to be group interiors, and no cut for $t_x$ in
$[g_x,f_x)$. Existence of both preceding marks follows already from
having two marks with the same nonsingleton label. The number rejected
is at most
\[
 B+4B+2(4B)=13B.
\]
Indeed the preceding marks are obtained by injections, and a cut lies
in at most one such time interval on each side, by strict increase of
the old heights.

Each of the two preceding marks gives a gap targeting $t_x$. For
example, if $z_x>q_t$, its immediate left neighbor on day $f_x$
must be strictly left of $q_t$, by screening. An earlier request
between them would have refreshed $z_x$. Both endpoints belong to the
same group. Lemma~\ref{lem:descent} now gives $A_{TSx}>A_{Tx}$,
and interiority gives $A_{Tx}>A_x$.

Require also that $Tx$ pass the first selection, doubling the bound
on rejections. At the last step of the gap list from $g_x$ to $f_x$,
the nearer endpoint at $f_x$ is either $z_x$ itself or $z_{STx}$.
In the first case its predecessor is $T^2x$. In the second case the first
selection applied to $Tx$ gives $A_{TSTx}>A_{T^2x}$. In either case
chaining the comparisons gives $A_{TSx}\ge A_{T^2x}$. The common
touch observation following Lemma~\ref{lem:previous} finishes the proof.
\end{proof}

%% file: sections/alternation.tex
\section{An asymmetric bound for forbidden alternations}\label{sec:ds}

Consider a sequence of $p$ blocks on $a$ letters. A letter occurs
at most once per block. We count incidences, writing $W$ for their
number. An alternation of length $r$ uses two distinct letters in
$r$ strictly increasing blocks, starting with either letter. There is
no order within a block. Put $\tw_0=1$ and $\tw_{j+1}=2^{\tw_j}$.

\begin{lemma}\label{lem:ds}
Suppose $p\le\tw_j$. Excluding alternations of length five gives
$W\le26a+15jp$. Excluding alternations of length six gives
\[
 W\le226a+\lambda_j p,\qquad \lambda_j=7(30j+1)j.
\]
\end{lemma}
\begin{proof}
We use the local and global decomposition for blocked
Davenport--Schinzel sequences~\cite{Niv,PettieDS}. Our alternations
must use distinct blocks. We give the recurrence for this convention
since an absolute coefficient of $a$ is important.
In a range where four-term alternations are forbidden, delete the
first two occurrences and the last occurrence of each letter.
If two letters remain in a block, they have occurrences in distinct
earlier blocks. Use them in order, take the earlier letter in the
common block and the other after it. This is a forbidden alternation.
Thus the cost in the range is at most $3a+p$. If even three terms
are forbidden, deleting the first and last suffices, giving $2a+p$.

Partition into $r$ consecutive pieces of at most $s$ blocks. There are
$g$ global letters occurring in more than one piece. Collapse each
piece to one block of its global letters, obtaining mass $W'$.
Any alternation in this projection lifts. Suppose that on at most
$s$ blocks the bound is $Ca+Dp$. Apply it separately to letters
local to each piece. Within each piece divide the global letters into
those making their first appearance there, those making their last,
and those appearing on both sides of the piece.

For forbidden length five, each of the first two classes forbids
length four within the piece, since one can extend at one end.
The third forbids length three. For length six the first two classes
forbid length five and the third forbids length four. Summing gives,
respectively,
\begin{align}
 W&\le C(a-g)+(D+3)p+6g+2W',\label{eq:dsfive}\\
 W&\le C(a-g)+(D+30j+1)p+52g+3W'.\label{eq:dssix}
\end{align}
The second line uses the first conclusion of the lemma.

First use~\eqref{eq:dsfive} with two pieces, $W'\le2g$.
Induction on $d$ for $p\le2^d$ gives $W\le10a+3dp$. Now induct on
$j$. In passing from $j-1$ to $j$, take $s=\tw_{j-1}$ and
$r=\lceil p/s\rceil$ when $p>s$. Thus $sr\le2p$ and $r\le2^s$.
Use the exponential bound on the projection, $W'\le10g+3sr$,
and the induction bound on local letters. The coefficient of $g$
is $6+2\cdot10=26$ and the increase in the coefficient of $p$
is at most $3+12=15$. This proves the first assertion.

For~\eqref{eq:dssix} keep $j$ fixed throughout. Two pieces first
give $58a+(30j+1)dp$ for $p\le\min(2^d,\tw_j)$. Repeat the tower induction,
now on an index $i\le j$ with $p\le\tw_i$. On the projection use
$W'\le58g+(30j+1)sr$. The coefficient is $52+3\cdot58=226$ and
the increment is at most $7(30j+1)$ per step. Set $i=j$.
\end{proof}

\subsection{A request forced by an alternation}
For a mark $x$ the cell $P_x$ is its own highest eligible cell, before
the outward extension in Section~\ref{sec:cells}. The \emph{row} of
an incidence will mean $E_x=(t_x,P_x)$. Starting at $s_{P_x}$,
let $u_x$ be the first day on which $z_x$ is touched and put
\[
 p_x=(u_x,z_x),\qquad a_x=\max\{0,h_{u_x}(z_x)\}.
\]
Use $s_x=s_{P_x}$ and $e_x=e_{P_x}$ for the endpoints of this cell's
lifetime. Thus
\begin{equation}\label{eq:four}
 a_x\le s_x\le u_x\le t_x\le e_x.
\end{equation}
The \emph{column} will mean $p_x$, which includes its day. The pair
$(E_x,p_x)$ determines $x$.

\begin{lemma}\label{lem:obstruction}
Suppose that in strictly increasing key order five marks have rows
$E,F,E,F,E$, where $E\ne F$ and the day of $F$ is no later than that
of $E$. If $x$ is the middle mark, and $b<c$ are the keys of the
two marks of $F$, some day $w$ satisfies
\[
 e_F<w<a_x,\qquad b<q_w<c .
\]
Here $e_F$ is the last day of the cell of $F$.
\end{lemma}
\begin{proof}
First suppose the two days coincide. Both cells then cover the middle
key, and the request lies outside both. In scan order an earlier cell covering a later mark qualifies
at that mark, since old heights increase. The comparisons from $E$
to $F$ and back would give equality of the cells. The days are thus
distinct.

Let $i$ be the earlier day. After touching $b,c$ on day $i$ the
first subsequent touch strictly between them requires a request
strictly between them. This follows by the two endpoint argument
of Lemma~\ref{lem:screen}, even if interior keys were also touched
on day $i$, since their heights are at most $i+1$. Thus the later
cell, which contains $[b,c]$, must start after $i$. At $u_x$ the
scan crosses $b$ or $c$, forcing $a_x>i+1$. So $z_x$ was actually
touched on day $a_x-1>i$. Apply the endpoint argument through this
day. The interior request it supplies must come after $e_F$.
\end{proof}

\begin{corollary}[Time sections]\label{cor:table}
Partition any subset of marks into tables. For each table and key
$z$ choose a number $c(z)$, possibly different in different tables.
Suppose each mark in a table satisfies
\[
 a_x\le c(z_x),\qquad c(z)\le e_x+1\quad(z\in K_{P_x}).
\]
If $N\le\tw_j$, the number of marks is at most $226$ times the
number of occupied table--row pairs plus $\lambda_j$ times the
number of occupied table--key pairs.
\end{corollary}
\begin{proof}
Use the keys as blocks and the rows as letters in each table.
Of six alternating terms one can take five beginning with the later
row. Lemma~\ref{lem:obstruction} contradicts
$a_x\le c(z_x)\le e_F+1$. Sum Lemma~\ref{lem:ds}.
\end{proof}

%% file: sections/visits.tex
\section{How many first visits are there?}\label{sec:first}
One column can be used in many rows. Conversely, changing the birth
of an interval can change the first visit to each of its keys.
We need a bound on the union over all intervals, with duplicates removed.

\subsection{Cuts of the offline execution}

Number a cut by the key immediately to its left, including the cut after
the last key. Place a point $(i,p)$ on day $i$ at cut $p$ unless a cell
$C$ straddles this cut and $s_C<i\le e_C$. Let $\Gamma$ be the resulting
point set. It includes both cuts next to a request when they exist.
On day $s_C$ the cuts just outside $C$ also belong to $\Gamma$:
a cell suppressing one would have to be an ancestor born earlier.

\begin{lemma}\label{lem:grid}
$|\Gamma|\le D_0$. Two points of $\Gamma$ differing in both coordinates
have a third point of $\Gamma$ in their closed rectangle.
\end{lemma}
\begin{proof}
For $(i,p)\in\Gamma$ take the highest live cell containing $p$ and
ending at $p$. A singleton is available. Charge its root occurrence
if possible. Otherwise the live parent extends to the right, hence
was born on day $i$. The edge determines the day and the cut.

Suppose $(i,p),(j,q)$ with $i<j$, $p\ne q$, bound an empty rectangle.
In particular $(i,q)$ is missing. Take a highest cell $C$ suppressing
cut $q$ on day $i$. Its boundary cut towards $p$ must be $p$.
Indeed $C$ cannot straddle $p$, and a suppressed intermediate boundary
cut would give a higher suppressing cell extending across it. Since
$(j,q)$ is present, $C$ expires before $j$. On day $e_C+1$, cut $p$
cannot be suppressed. A cell suppressing it would have been live at
$e_C$ and extended across the boundary of $C$, so would be an ancestor
surviving longer than $C$. Thus $(e_C+1,p)$ is a third point.
\end{proof}

\subsection{A charging rectangle}
For $x,Sx\in U$ define
\[
 B_x=(g_x,t_x]\ \times\
 \{p:\min(q_{t_x},z_x)\le p<\max(q_{t_x},z_x)\}.
\]
Here the first coordinate is a day and the second is a cut.
The times $g_x$ and $f_x$ serve different purposes. After $g_x$ and
before $t_x$ the ray $[q_{t_x},z_x)$ contains no touch. Indeed, on
this ray the maximum height immediately before the scan is exactly
$g_x+1$, attained at $z_{Sx}$, the preceding record. Also the closed ray contains no request
on the intervening days. For the additional endpoint $z_x$ this follows
from exclusion by $A_x$, live from $g_x$ through $t_x$ by eligibility
at $Sx$.

\begin{lemma}\label{lem:rectangle}
At most $2|\Gamma|$ marks with $x,Sx\in U$ have points of
$\Gamma\cap B_x$ on both sides of the division $i\le f_x$, $i>f_x$.
\end{lemma}
\begin{proof}
For any such mark choose a pair on opposite sides minimizing the sum
of the coordinate distances. Its closed rectangle contains no third
point of $\Gamma$, since the third point could replace one of the pair.
By Lemma~\ref{lem:grid} this is a consecutive vertical pair.

Suppose $B_x,B_y$ contain the pair. If $t_x<t_y$, then
$g_y<t_x<t_y$. The request of day $t_x$ is outside the closed ray of
$y$, and $z_x$ is outside its half-open ray. Since the cut intervals
overlap, the closed ray of $y$ is contained in that of $x$.
We claim
\begin{equation}\label{eq:pivot}
 f_y\le g_x\quad\text{or}\quad t_x\le f_y .
\end{equation}
Otherwise the touch of $z_y$ on day $f_y$ is forbidden by the empty
ray of $x$, except possibly at $z_x$ itself. In that case the touch
of $z_x$ at $t_x$ contradicts the definition of $f_y$. If $t_x=t_y$,
the marks are on the same side, and we take $x$ farther out. Then
$f_y\le g_x$ by the order of records. In all cases the pair cannot
straddle both divisions. There are at most $|\Gamma|$ consecutive
vertical pairs. This even proves the claim without using the additional
allowance for horizontal pairs in the formal accounting.
\end{proof}

\begin{proposition}\label{prop:small}
Let $\mathcal P$ be the union, over all nonsingleton cells and all
keys in them touched at least twice during their lifetime, of the
first such marks. Then
\[
 |\mathcal P|\le3b+2D_0,\qquad
 |\{p_x:x\in\calM\}|\le4b+2D_0,\qquad
 |\{E_x:x\in\calM\}|\le2b+2D_0.
\]
Furthermore, with the indicated numbers of exceptions,
\begin{align}
 x,Sx\in U,\quad P_x=P_{Sx} &\qquad (2b+2D_0),\label{eq:rowgood}\\
 x,Tx\in U,\quad p_x=p_{Tx} &\qquad (8b+4D_0).\label{eq:colgood}
\end{align}
\end{proposition}
\begin{proof}
Map each first mark in the union to its next actual touch $x$.
This is injective. Require $x,Sx,Tx\in U$, at cost at most $3b$.
If the witnessing cell is $C$, then
\[
 g_x\le d_x<s_C\le f_x<t_x .
\]
The boundary of $C$ towards the current request gives a point of
$\Gamma$ on day $s_C$ in $B_x$. A cut adjacent to the request gives
another on day $t_x$. Lemma~\ref{lem:rectangle} applies. For $x\in U$,
$P_x\ge A_x$ is nonsingleton and its lifetime contains a previous
touch of $z_x$, giving the second bound.

For~\eqref{eq:rowgood}, exclude $x$ or $Sx$ outside $U$. The cell
$P_x$ contains $z_{Sx}$. If $s_x\le g_x$ it qualifies there and any
higher choice would also qualify at $x$. Otherwise
$g_x<s_x\le f_x$ and the same two cuts pay for $x$. Each row has
a first representative where~\eqref{eq:rowgood} fails, since following
a successful $S$ strictly decreases distance to the request. This
bounds the number of rows.

Finally if $x,y$ have the same key and $u_y<t_x\le t_y$, the cell
$P_y$ was eligible at $x$. Hence $P_x\ge P_y$ and $u_y\le u_x$.
When $x,Tx\in U$, a strict increase from $u_{Tx}$ to $u_x$ therefore
forces $p_x=Tx$. A strict decrease means $p_{Tx}$ can never be used
again in this column. In either direction each member of $\mathcal P$
is charged at most once. Adding $2b$ proves~\eqref{eq:colgood}.
\end{proof}

\subsection{Reading a row at an earlier time}\label{sec:transport}

For a nonsingleton cell $C$ live at $t$, form the list of first visits
to keys in $C$ from $s_C$ up to but excluding $t$, in increasing key
order. It suffices to keep visits in $\mathcal P$. Call a visit
\emph{left} if its request is to the left of the key. All left visits
precede the right visits. To check this, take keys $v<w$ with the
visit to $w$ from the left. Its scan crosses $v$, which therefore
cannot have been visited earlier since $s_C$. If $v$ is visited later,
a request on the right would cross the refreshed $w$. Moreover
\begin{equation}\label{eq:visitorder}
 a_v\le a_w,\qquad u_v\ge u_w,\qquad q_{u_v}\ge q_{u_w}
\end{equation}
for the first visits in question. The first inequality uses the old
height at $v$ at the visit to $w$. It is unchanged up to the visit to
$v$. For the last inequality, an earlier request at $q_{u_w}$ screens
$v$ from a later approach farther to the left. Reflect the key order
for two right visits.

Put $\Delta=30b+18D_0$. We record precisely the local conditions needed
below. Write $V=S^{-1}T$, with composition from right to left. Thus $Vx$
is the outward neighbor of $Tx$ when the step is genuine.
Call a mark regular if
\begin{enumerate}
\item $x,Sx,Tx\in U$, $P_x=P_{Sx}$, $p_x=p_{Tx}\in\mathcal P$,
and $u_x<d_x$,
\item the two neighbors $Vx,STx$ of $Tx$ are selected and have
the same highest eligible cell as $Tx$.
\end{enumerate}
There are at most $\Delta$ exceptions. For the first line intersect
\eqref{eq:rowgood}, \eqref{eq:colgood} and \eqref{eq:colgood} at $Tx$.
Then $p_x=p_{T^2x}$ and $T^2x\in U$, giving $u_x<d_x$.
For the second line require $Vx\in U$ and use~\eqref{eq:rowgood}
at $Tx$ and $Vx$. These exclusions fit the stated allowance.
Call $x$ \emph{good} if $x$ and $Tx$ are regular. At most $2\Delta$
marks fail this test.

\begin{lemma}[Transport]\label{lem:transport}
Suppose $x,Sx,\ldots,S^i x=y$ are good. The visits $p_y$ for all
such $y$ occur in the first-visit list for $(f_x,P_{Tx})$ between
the visits of the neighbors $Vx,STx$, inclusive. Also
\[
 P_{Tx}>P_x,\qquad
 s_{Tx}\le s_{Ty},\qquad f_y\le f_x .
\]
\end{lemma}
\begin{proof}
Both neighbors of $Tx$ belong to $A_{Tx}$. The cell $P_x$ cannot
contain both, since it is live at $f_x$ and the neighbor towards
$q_{t_x}$ would screen $x$. Thus $A_{Tx}>P_x\ge A_x$.
Using this comparison at $Tx$ with~\eqref{eq:split} gives
\[
 P_{TSx}\ge A_{TSx}\ge A_{T^2x}>P_{Tx}.
\]
Consequently the births in the preceding rows are nondecreasing
as we move inwards, whereas their days strictly decrease. Iterate.
All the current marks have cell $P_x$. The visit $p_y=p_{Ty}$
is at or after $s_{Ty}$ and before $f_y$, so is a first visit in
$P_{Tx}$ as well. Finally no touch of day $f_x$ lies in
$[q_{t_x},z_x)$, by screening. Thus $z_y$ lies between the two
neighbors of $Tx$. Both neighbors have their first visits in the
same list by regularity.
\end{proof}

%% file: sections/scales.tex
\section{Two scales for an incidence}\label{sec:scales}
Write $B_i(t)=\lfloor t/2^i\rfloor$. For $a\le b$ let $L_H(a,b)$
be the least $i$ with $B_i(a)=B_i(b)$, truncated at $H$. We will use
the identity
\begin{equation}\label{eq:max}
 L_H(a,c)=\max\{L_H(a,b),L_H(b,c)\}\qquad(a\le b\le c).
\end{equation}
It follows by nesting of binary blocks, including when the maximum is
truncated. Take $N\le 2^H$, $H<2^M$, $N\le\tw_j$. Define the
\emph{column scale} $C_x$ and the \emph{row scale} $R_x^*$ by
\[
 C_x=L_H(a_x,u_x),\qquad R_x^*=L_H(s_x,t_x).
\]
We abbreviate $R_x^*$ to $R(x)$ and $C_x$ to $C(x)$ below. The row $E_x$ determines $R(x)$, and the column $p_x$ determines $C(x)$. They measure the scale
of the binary block containing an interval, which can be large even
for consecutive dates on opposite sides of a block boundary.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\draw[->] (0,0)--(11.7,0) node[right]{day};
\foreach \x/\l in {1/a_x,3/s_x,7/u_x,9/t_x}
 {\draw (\x,-.08)--(\x,.08) node[below=6pt]{$\l$};}
\draw[very thick,blue!55!black] (1,.28)--(1,.51)--(7,.51)--(7,.28);
\draw[very thick,red!65!black] (3,.86)--(3,1.09)--(9,1.09)--(9,.86);
\node[anchor=west] at (7.1,.51) {\small column};
\node[anchor=east] at (2.95,1.09) {\small row};
\foreach \x/\v in {2/8,6/12,10/16}
 {\draw[densely dashed] (\x,-.65)--(\x,1.40) node[above] {\footnotesize $\v$};}
\draw[<->] (2,-.72)--(10,-.72) node[midway,below]{$2^i$};
\end{tikzpicture}
\caption{Choosing a common time. For $(a_x,s_x,u_x,t_x)=(7,9,13,15)$
and $H\ge4$, the column scale is $4$ and the row scale is $3$.
At $i=3$ both $s_x$ and $u_x$ are in the block $[8,16)$. Either
its left endpoint $8$ or its midpoint $12$ can serve as the section.}
\label{fig:time}
\end{figure}

\subsection{Choosing a time from a scale}
Call an incidence local if $B_H(s_x)=B_H(u_x)$. For a nonlocal
incidence take the next multiple of $2^H$ after $s_x$. It is at most
$u_x$, and depends only on the row. Use these multiples as table
indices and as constant sections in Corollary~\ref{cor:table}.
There are at most $N\lfloor m/2^H\rfloor\le m$ occupied
table--key pairs. Hence the number of nonlocal incidences is at most
\begin{equation}\label{eq:remote}
 226(2b+2D_0)+\lambda_j m.
\end{equation}

\begin{lemma}\label{lem:cut}
On any set of local incidences, assign to each $x$ an integer $i_x$
between $C(x)$ and $R(x)$ inclusive, in either order. Their number
is at most
\[
 678\card{\{(i_x,E_x)\}}+3\lambda_j\card{\{(i_x,p_x)\}}.
\]
\end{lemma}
\begin{proof}
For $i=i_x$, the dates $s_x,u_x$ are in the same $i$-block by
\eqref{eq:four} and the smaller scale, using locality at the cap.
If $i>0$, the larger scale implies that $a_x,t_x$ are in different
$(i-1)$-blocks. Thus $[a_x,t_x]$ contains the left endpoint, midpoint
or next boundary of the $i$-block containing $s_x,u_x$
(Figure~\ref{fig:time}). At $i=0$ use $s_x=u_x$. Each side of
the incidence can compute the same list of at most three dates from
$i$ and its own data. Use $(i,\text{chosen date})$ as table number.
Apply Corollary~\ref{cor:table}, using the date as the section.
\end{proof}

For equal scales the choice $i_x=C(x)=R(x)$ costs one pair per row
and column. The issue is that $H$ is of order $\log N$, and we
cannot afford to repeat even a linear estimate $H$ times. We use
a second binary partition, this time of the \emph{scales}.

\begin{lemma}\label{lem:decode}
Consider either $C(x)<R(x)$ or $R(x)<C(x)$, restricted to local
incidences. Write $\alpha_x<\beta_x$ for the ordered scales. Suppose
$\rho$ on all marks satisfies
\[
 \rho(x)=\rho(Sx)=\rho(Tx)
\]
with at most $k_0$ exceptions, and agrees with $L_M(\alpha_x,\beta_x)$
on the indicated incidences with at most $k_1$ exceptions. Their number
is at most
\begin{equation}\label{eq:charge}
 k_1+\mathcal D(k_0),\quad
 \mathcal D(k_0)=678(2b+2D_0+k_0)+3\lambda_j(2\Delta+k_0).
\end{equation}
\end{lemma}
\begin{proof}
Discard the $k_1$ errors. For $r=\rho(x)$, the two scales lie in
consecutive halves of a common block of length $2^r$, since
$\beta_x\le H<2^M$. Choose
\[
 i_x=(B_{r-1}(\alpha_x)+1)2^{r-1}-1.
\]
This is the last position of the left half and is determined by $r$
and either endpoint. Bound distinct $(\rho,E_x)$ pairs by following
$S$ to the first change or a failure of~\eqref{eq:rowgood}. For
$(\rho,p_x)$ follow $T$ to a change or failure of goodness.
The distances or days strictly decrease until a failure. These are
counts on the full set of marks, so discarding the $k_1$ errors did
not introduce $k_1$ new breaks. Lemma~\ref{lem:cut} proves the claim.
\end{proof}

\subsection{Counting positive values separately from changes}
We give the elementary argument used repeatedly below. For permutations
$P,Q,R$ of a finite set, let $v$ take integer values in $[0,d]$ and
assume
\[
 v(Px)+v(Qx)\le v(Rx)
\]
except at $l$ arguments. Put $\bits(0)=0$ and $\bits(a)=1+\ell(a)$
for $a>0$. When $a+b\le c$,
\[
 {\bf1}_{a>0}+\bits(a)+\bits(b)\le2\bits(c).
\]
Indeed if both summands have the bit length of $c$ and are positive,
their sum has greater bit length. At exceptional arguments add
$3+2\ell(d)$ on the right. Summing and cancelling by permutation gives
\begin{equation}\label{eq:support}
 \card{\{x:v(x)>0\}}\le l(3+2\ell(d)).
\end{equation}
For changes we use a different estimate. If $v(Px)\le v(Qx)$ except
at $l$ arguments, then their zero tests disagree at most $2l$ times.
The two zero sets have the same size. More generally a one-way
implication along a permutation failing $l$ times gives an equivalence
with at most $2l$ failures. Pulling a test back by any fixed word in
permutations preserves the number of failures.

\paragraph{Common local comparisons.}
Hereafter put $V=S^{-1}T$, so $SV=T$. On good marks
\begin{equation}\label{eq:tilt}
 C(Tx)=C(x),\quad R(Tx)\le R(x)=R(Sx).
\end{equation}
If $x,Sx,Vx$ are good we also have
\begin{equation}\label{eq:slope}
 R(TSx)\le R(TVx)\le R(Tx).
\end{equation}
For the first inequality use the chain
$P_{TSx}\ge A_{TSx}\ge A_{T^2x}\ge A_{T^2Vx}>P_{TVx}$
and $t_{TSx}\le t_{T^2x}\le t_{TVx}$. The second follows
from~\eqref{eq:tilt} at $Vx$.

A function on first visits is ordered if it is nondecreasing in key
order in each list of Section~\ref{sec:transport}. By
Lemma~\ref{lem:transport}, for any ordered function $r$, the values
$r(p_{S^i x})$ along a good stretch lie between $r(p_{Vx})$ and
$r(p_{STx})$ and form a monotone sequence. In particular for
$w(x)=|r(p_x)-r(p_{S^2x})|$,
\begin{equation}\label{eq:band}
 w(x)+w(S^2x)\le w(Vx),\qquad w(Sx)\le w(Vx)
\end{equation}
whenever $x$ through $S^4x$ are good. The intervals for the two
summands meet at the value at $S^2x$.

The $0,1$ indicator of a right first visit is ordered. The first
inequality and~\eqref{eq:support} give at most $30\Delta$ nonzero
widths. By monotonicity on a good triple, first-visit direction
therefore changes from $x$ to $Sx$ at most $36\Delta$ times.
On a pair of good marks with common first-visit direction, $C(x)$
is nondecreasing on moving to $Sx$ if the first visit and current
scan approach from the same side. It is nonincreasing otherwise,
by~\eqref{eq:visitorder}. Whether the two sides agree is unchanged
on the pair.

Fix a sign, either $C<R$ or $R<C$. We need the sign predicate to
have the same truth value at $x,Sx,Tx$. Along $S$, combine the
predicate with agreement of the two sides by taking their logical
equivalence. This Boolean can change in only one specified direction
on the good pairs just described, by monotonicity. The other direction
has the same count. Thus at most $2(4+36)\Delta$ changes of this
Boolean occur. Along $T$ use~\eqref{eq:tilt} and the same argument.
This gives at most $122\Delta$ exceptions in total.
We pay $2\Delta$ for goodness at $x$, $36\Delta$ for
direction, $80\Delta$ for the combined Boolean and $4\Delta$ for the
two implications along $T$. For $C<R$, the implication from $Tx$ to
$x$ already holds at every good $x$, by~\eqref{eq:tilt}. Its converse
costs at most $2\Delta$ by permutation, giving $120\Delta$ in all.
Call goodness at $x$, agreement of first-visit direction at $x,Sx$,
and agreement of the chosen sign at $x,Sx,Tx$ the \emph{local conditions}.

\subsection{The case \texorpdfstring{$C<R$}{C<R}}\label{sec:forward}
Define
\[
 F_s(a)=L_M(\min(a,s),s),\quad J(x)=F_{R(x)}(C(x)),\quad
 v(x)=(J(x)-J(Tx))_+ .
\]
Here $J$ is zero outside $C<R$. Define the ordered reading at
reference $s$ to be $F_s(C(x))$ at a left visit and
$2M+1-F_s(C(x))$ at a right visit. Order follows
from~\eqref{eq:visitorder}. Let $w(x)$ be the absolute difference
of the readings of $x,S^2x$ at reference $R(Sx)$, set to zero
unless $C(Sx)<R(Sx)$.

\begin{lemma}\label{lem:fwd}
The two inequalities~\eqref{eq:band} hold for this $w$ with at most
$600\Delta$ exceptions. Also, with at most $600\Delta$ exceptions,
\begin{equation}\label{eq:gain}
 v(x)+v(Vx)\le v(Sx)+w(V^2x).
\end{equation}
\end{lemma}
\begin{proof}
For~\eqref{eq:band} impose the local conditions at $x,\ldots,S^4x$.
If the sign is false the left sides vanish. Otherwise for all five
marks $y$, $C(y)=C(Ty)\le R(Ty)\le R(Tx)$ by transport.
At reference $R(Tx)$ apply~\eqref{eq:band} for a fixed ordered
reading. Raising the reference to $R(x)$ in a current-row difference
can only shrink it: by~\eqref{eq:max} this replaces both heights by
their maximum with the same number. The endpoints have the same
first-visit direction. This proves the first assertion.

For~\eqref{eq:gain} impose the conditions at
$x,Sx,Vx,Tx,STx$. Write $u=Vx$ and set
\[
 \begin{gathered}
 l=R(TSx),\quad r=R(Tu),\quad s=R(Tx)=R(u),\quad t=R(x),\\
 a=C(x),\quad b'=C(u),\quad c=C(Sx).
 \end{gathered}
\]
If the left side is nonzero the sign holds at $x,u,Sx$ and at their
predecessors. By~\eqref{eq:slope}, $l\le r\le s\le t$.
We have $c\le l$, $b'\le r$ and $a=C(Tx)\le R(T^2x)\le r$.
At reference $r$, the three values for $x,u,Sx$ lie between the
readings at the neighbors of $Tu$. Indeed the readings for $x,Sx$
lie between those for $u,STx$ by transport at $x$. Transport again
at $u$, using $Su=Tx$, gives the assertion. Thus
\[
 |F_r(a)-F_r(c)|,\ |F_r(b')-F_r(c)|\le w(V^2x).
\]
This remains valid across directions since the separation between
the two ranges of the reading is at least the absolute difference of
the unreflected heights.

To see why only one error is needed, put $A=F_r(a)$, $B'=F_r(b')$,
$C'=F_r(c)$, $p=L_M(r,s)$ and $q=L_M(r,t)$. By~\eqref{eq:max}
the left side of~\eqref{eq:gain} equals
\[
 (q-\max(A,p))_+ + (p-B')_+ .
\]
If $p\le B'$ this is at most $(q-A)_+$. Otherwise it is at most
$q-B'$. Either bound is at most $(q-C')_++w(V^2x)$,
and $(q-C')_+\le F_t(c)-F_l(c)=v(Sx)$.
\end{proof}

The zero test of $w$ is unchanged at $x,Sx,Vx$ except at
$2400\Delta$ arguments, by the two comparisons in~\eqref{eq:band}.
Put $\bar v=v$ where $w=0$ and $\bar v=0$ elsewhere. Requiring
stability of the zero test at $x$ and $Vx$ changes~\eqref{eq:gain}
to
\[
 \bar v(x)+\bar v(Vx)\le\bar v(Sx)
\]
with at most $5400\Delta$ exceptions. Consequently the joint condition
$w=\bar v=0$ fails at most $6000\Delta(3+2\ell(2M+1))$ times by
\eqref{eq:support}, and changes along $S,V$ at most $24000\Delta$
times. Define $\rho=J$ where the joint condition holds and $\rho=0$
elsewhere. At a retained position $J(Tx)=J(x)$ by~\eqref{eq:tilt}
and $J(Sx)=J(x)$ by monotonicity between equal endpoints. Requiring
the local conditions at $x,Sx,S^2x$ and stability of the joint test
at $x,Vx$ gives Lemma~\ref{lem:decode} with
\begin{equation}\label{eq:forcost}
 k_0=48360\Delta,\qquad k_1=6000\Delta(3+2\ell(2M+1)).
\end{equation}

\subsection{The case \texorpdfstring{$R<C$}{R<C}}\label{sec:reverse}
In this case raising the reference in the argument for
Lemma~\ref{lem:fwd} would compare the widths in the wrong direction.
We first measure a vertical difference above a \emph{triple} of
neighboring readings. Only after taking out the positive differences
do we measure the widths of the triples.

Redefine $J(x)=L_M(R(x),C(x))$ and $D(x)=L_M(R(Tx),R(x))$ if
$R(x)<C(x)$, and set both to zero otherwise. Write $h(x),l(x)$ for
the maximum and minimum of $J(x),J(Sx),J(S^2x)$. In this subsection
$h$ with a mark argument always denotes this maximum.
Put $i_0=1342\Delta$. Except at $i_0$ arguments we may require
the local conditions at $x,Sx,\ldots,S^8x,Tx,Vx$.
The following conclusions then hold:
\begin{align}
 J(Tx)&=\max(J(x),D(x)),\label{eq:older}\\
 D(x),D(Vx)&\le D(Sx),\quad D(x)\le D(S^6x),\label{eq:depth}\\
 h(Sx),h(S^2x)&\le h(Vx),\label{eq:cover}\\
 l(Vx)&\le\max(J(S^j x),D(x))\le h(Vx)
       \qquad(j=2,6).\label{eq:limits}
\end{align}
Also the nine readings of $J$ in the current row are monotone.
To verify these facts use~\eqref{eq:max} for~\eqref{eq:older}
and~\eqref{eq:slope} for the older comparison in~\eqref{eq:depth}.
Along the row, $R(TSx)\le R(Tx)$ by transport, and $R(Sx)=R(x)$.
For the last two lines read every current mark $y=S^j x$,
$1\le j\le6$, at the old reference $R(Tx)$ in the case $R<C$.
Its new value is $\max(J(y),D(x))$. The first visits of $Vx,Tx,STx$
have the same direction. Hence $C(y)$ lies between the two outer
values, by Lemma~\ref{lem:transport} and~\eqref{eq:visitorder}.
The reading $a\mapsto L_M(\min(a,R(Tx)),a)$ is nondecreasing.
The new value is therefore in the old triple's range. When the
sign is false all the current values in question are zero, and the
old middle value is zero. This proves~\eqref{eq:cover}
and~\eqref{eq:limits}. Monotonicity uses the same ordering on the
current row.

\paragraph{Vertical excess.}
Let $v(x)=(J(Tx)-h(x))_+=(D(x)-h(x))_+$, where the second equality
uses~\eqref{eq:older}. We claim that with at most $5i_0$ exceptions
\begin{equation}\label{eq:branch}
 v(Vx)+v(VS^{-1}x)\le v(Sx).
\end{equation}
Use the four comparisons at $x,Sx,Vx,S^{-1}x,VS^{-1}x$.
The first summand is bounded by
$(D(Sx)-\max(D(x),h(Sx)))_+$ since $h(Vx)$ dominates both
$J(Tx)$ and $h(Sx)$. The second is at most $(D(x)-h(Sx))_+$
by~\eqref{eq:depth} and~\eqref{eq:cover} at $S^{-1}x$.
The bounds add to $v(Sx)$. The zero test of $v$ is stable along
$S,V$ except at $30i_0$ marks. Indeed compare $v(Vx)$ to $v(Sx)$
and, by a shift, to $v(S^2x)$. There are at most $10i_0$ disagreements
for each test, hence at most $20i_0$ along $S$ and at most a further
$10i_0$ in requiring both comparisons at the same argument.

\paragraph{Horizontal width.}
Set $w(x)=h(x)-l(x)$ if $v(x)=0$, and zero otherwise. Then
\begin{equation}\label{eq:two}
 w(S^2x)+w(S^4x)\le w(Vx),\qquad w(S^3x)\le w(Vx)
\end{equation}
with at most $182i_0$ exceptions. To see this, require the four
comparisons at $x,S^6x$ and stability of the zero test at
$x$ through $S^5x$. If $v(x)>0$ the left sides vanish.
Otherwise $D(x)\le h(x)$ and $D(S^6x)\le h(S^6x)$.
For an increasing row, $h(x)=J(S^2x)$, so the maximum with $D(x)$ in
\eqref{eq:limits} has no effect. For a decreasing row use
$D(x)\le D(S^6x)\le h(S^6x)=J(S^6x)$. Thus the interval with endpoints $J(S^2x),J(S^6x)$
lies in $[l(Vx),h(Vx)]$. Split at $J(S^4x)$ for the first inequality
and use the subinterval with endpoints $J(S^3x),J(S^5x)$ for the second.

Using the zero tests at $S^2x,S^3x,Vx$ in~\eqref{eq:two} bounds the
number of failures of stability for $w$ along $S,V$ by $10\cdot182i_0$.
Indeed two tests costing $2\cdot182i_0$ each first give the comparison
along $S$, then two shifts and one more test give the simultaneous
comparison. Thus the joint zero test changes at most $1850i_0$ times.
By~\eqref{eq:support} applied to~\eqref{eq:branch} and~\eqref{eq:two}
it fails at most $187i_0(3+2\ell(M))$ times.
Keep $J$ on the joint zero set and put $\rho=0$ elsewhere.
On this set the triple is constant, and~\eqref{eq:older} implies
$J(Tx)=J(x)$. The two comparisons of the joint test at $x,Vx$ and
one use of~\eqref{eq:older} give
\begin{equation}\label{eq:revcost}
 k_0=3701i_0,\qquad k_1=187i_0(3+2\ell(M)).
\end{equation}
This finishes the second application of Lemma~\ref{lem:decode}.
The separation of $k_0$ from $k_1$ in that lemma is the reason the
width estimate can be used without a product of logarithmic factors.

%% file: sections/assembly.tex
\section{Summing the bounds}\label{sec:assembly}

\begin{proposition}\label{prop:board}
On any family of cells as in Section~\ref{sec:cells}, with
$N\le2^H$, $H<2^M$, and $N\le\tw_j$,
\[
 |\calM|\le 110\,000\,000\,000
 (1+\lambda_j+\ell(2M+1))(b+D_0+m).
\]
\end{proposition}
\begin{proof}
For clarity, the complete sum before rounding up is bounded as follows.
Write $a=2b+2D_0$, $c=4b+2D_0$ and $i_0=1342\Delta$. Use
\eqref{eq:remote}, Lemma~\ref{lem:cut} for equal scales, and
Lemma~\ref{lem:decode} with \eqref{eq:forcost} and~\eqref{eq:revcost}.
This gives
\begin{align*}
 |\calM|\le{}&226a+\lambda_j m+678a+3\lambda_j c\\
 &+\mathcal D(48360\Delta)+6000\Delta(3+2\ell(2M+1))\\
 &+\mathcal D(3701i_0)+187i_0(3+2\ell M).
\end{align*}
Substitute~\eqref{eq:charge}, $\Delta=30b+18D_0$ and
$\ell M\le\ell(2M+1)$, and collect coefficients. In particular
$\lambda_j$ multiplies only the counts of the changes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The empty word is immediate. For $m>0$, abbreviate $\opt(X)$ by $C$.
By Lemmas~\ref{lem:forest} and~\ref{lem:groups},
\[
 B\le N+6C+336C\le345C,\qquad
 b+D_0+m\le(26\cdot345+3+84+1)C=9058C.
\]
Set $H=1+\ell(N)$, $M=1+\ell(H)$. Thus
$H\le\ell(k)+2$ since $1\le k$ and $N\le2k+1$.
In particular $M\le L_2(k)+2$, so $\ell(2M+1)\le4+\ell(L_2(k))$.
There is a $j$ with $2k+2\le\tw_j$ and $j^2\le16L_3(k)$.
Indeed put $i=\ell(\ell(L_2(k)))$ and $j=i+4$.
By induction $i+1\le\tw_i$. Thus $\ell(L_2(k))<2^{i+1}\le\tw_{i+1}$ and
$L_2(k)<\tw_{i+2}$. Thus $\ell(k)<2^{L_2(k)}\le\tw_{i+3}/2$.
It follows that $2k+2\le2^{\ell(k)+2}\le\tw_{i+4}$. Also $(i+4)^2\le16\cdot 2^i$ by induction, and
$2^i\le L_3(k)$. Consequently
\[
 1+7(30j+1)j+\ell(2M+1)\le3477L_3(k).
\]
Apply Proposition~\ref{prop:board} and then Lemma~\ref{lem:startup}.
The coefficient is $2\cdot110\,000\,000\,000\cdot3477\cdot9058$.
Monotonicity gives the estimate in $n$.
\end{proof}

%% file: sections/online.tex
\section{An online realization from the prescribed tree}\label{sec:online}
The online simulation of geometric solutions is due to Demaine
et al.~\cite[Lemma 2.3]{geometry}. We include the implementation
argument to specify the initial state and the costs in
Theorem~\ref{thm:online}. Throughout this section the keys and
heights are those of the original tree, before compression.

\subsection{Representing equal heights}
A cut of a tree is described by an alternating list of holes and
exposed keys, starting and ending with a hole. A move of cost at most
$c$ between trees means they have the same such list for some
exposure of at most $c$ keys, possibly zero. Moves compose with additive
upper bounds. In the intermediate tree take the union of the two
exposures, and refine each end by opening the corresponding holes.
This also shows that a specified exposure at the output can be included
in a composite move at additional cost at most its size.

In a nonempty interval of keys, treat all keys of maximum height as
separators. The intervening trees, including empty ones at either end,
are the pieces of the next lower heights. Represent these pieces
recursively. The separators of a single height are kept in the following
binary representation. The associated nonnegative integer credit will
be the potential.
\begin{itemize}
\item A level-zero piece is a lower tree with its credit. A level-$(h+1)$
piece consists of two level-$h$ pieces with a separator between them,
represented as a tree rooted at the separator. Its credit is the sum
of the two credits plus 40.
\item A list at level $h$ can be a single level-$h$ piece or two such
pieces joined by a separator with no extra credit. Alternatively keep
a list at level $h+1$ in the middle and at most one level-$h$ piece
at each end. Each present end piece is joined by its adjacent
separator, first the right one and then the left one. If their credits
and the middle credit sum to $q$, any nonnegative $p$ with $q\le p+8$
is allowed for the list.
\end{itemize}
A height class is represented by a level-zero list. An empty tree has
zero credit. A level-$h$ piece has credit at least $40h$ and a list
at least $32h$, by induction. Any ordered sequence of lower trees
with $r$ separators can be built with at most their total credit plus
$40r$: pair consecutive pieces, leave an odd last piece at the end,
and recurse on the pairs. Each extra 40 is charged to a different
separator. The prescribed tree at negative depths is already a
representation with zero credit, since the root in each subtree is
its unique maximum.

\begin{lemma}\label{lem:open}
If a prescribed maximum key belongs to a represented tree of credit
$p$, a move of cost $c$ makes it the root, with represented sides
of credits $p_l,p_r$ such that $c+p_l+p_r\le p+8$.
\end{lemma}
\begin{proof}
At arbitrary level $h$ allow two outputs. One splits the list at a
separator. The other isolates a level-$h$ piece containing the key
with a list on either side when present, attached by the neighboring
separators. Count the credits of all output lists and the isolated
piece. The bound is the same. At level zero the second outcome is
impossible for a maximum key.

For one or two pieces the assertion follows by choosing the output
according to the position of the key. For a list with ends, a request
in an end piece or at its separator only needs to detach that end
and rewrap the middle with the other end. The wrapper can deduct
8 from the middle and remaining end credits since the middle has
credit at least 32. At most two separators move.

Otherwise recurse in the middle. If it splits, reattach the ends
to the corresponding sides of the split. Each new wrapper can deduct
8 since each side is a list one level higher. The old wrapper costs
at most 8 to undo, lifting the middle move past two ends costs at most
two keys, and rerooting at the split separator uses at most three.
Thus the extra charge above the recursive bound is at most
$8+2+3-16\le0$.

If the recursion isolates a pair $(a,y,b)$, open it, releasing 40.
In inorder the pieces now occur as
\[
  L,\ A,\ a,\ b,\ B,\ R,
\]
with $L,R$ the original optional ends and $A,B$ the optional
higher-level lists returned on each side. Consecutive present
terms have one separator between them. For a split at $y$ put
$L,A,a$ together and $b,B,R$ together. For a key in $a$ isolate $a$
and use $L,A$ and $b,B,R$ as the sides. For a key in $b$ use
$L,A,a$ and $B,R$. Each side is a wrapper or a list of at most
two pieces if its middle is absent. Omit an empty side. Besides
the two ends lifted through the move, at most five separators are
exposed, paid by the released credit even after undoing the old
wrapper. This proves the induction.
\end{proof}

\subsection{Gathering a geometric row}
If an interval contains a record, it contains a maximum-height key of
the interval that is a record. For a request outside the interval take
the nearest maximum, since before the first record the earlier
heights must be below that record. For a request inside, choose a
maximum nearest to it. In either case all intervening heights are
strictly smaller.

Start with the whole tree. If an interval contains no record leave it
as a hole. Otherwise split at such a maximum by Lemma~\ref{lem:open}
and apply the same procedure on both sides. For $r$ records we
obtain a move of cost $c$ followed by an exposure of exactly the
records, with
\[
 c+\sum_{\text{holes }a}p_a\le p+10r .
\]
Indeed each split costs at most 8 amortized and joining the
two child moves under the split root costs at most two more.
The records acquire one common height greater than all old heights.
Rebuilding their list costs at most $40r$ in additional credit, and
every hole still has its old representation. Composing with the
exposure of the $r$ records gives a single legal action of size $c'$
and next potential $p'$ satisfying
\[
 c'+p'\le p+51r.
\]
All records are exposed by this action. In the output there is a cut
whose exposed set is exactly the row. This last property specifies the
realized algorithm even though the action may expose additional keys.

Choose one admissible transition for every reachable state and
request. The state includes the past, the current tree and its
credit. These choices require no future requests. Summing from
initial credit zero proves
\begin{equation}\label{eq:material}
 G(T_0,X)\le A(X)\le 51G(T_0,X)
\end{equation}
for all prefixes at once.

\subsection{Rotation and pointer costs}
An exposure on $c$ keys containing $q$ has a canonical intermediate
tree rooted at $q$, with the exposed keys on the left forming a
right chain and those on the right forming a left chain. The holes
stay in order. It takes at most $c-1$ rotations to reach this tree.
For example, suppose $q$ is in the left subtree, with $a$ exposed
keys on the left and $b$ on the right. Center the left subtree in at
most $a-1$ rotations, then rotate $q$ up once. The old root now has
a left chain on its left. Incorporating the $b$ exposed keys on its
right into that chain costs at most $b$ rotations. If $b>0$, rotate
the right child up, insert its former left subtree by the same procedure
at the old root, and then insert its right subtree. The two recursive
subtrees have $b-1$ exposed keys in total. The cost is at most
$(a-1)+1+b=c-1$. Reflect for the other case. If $q$ starts at the
root, forming the two chains costs at most $a+b$ by the same insertion
procedure. The two exposures defining an action therefore
meet in the same tree. Search for $q$ there at cost one, then reverse
the second sequence of rotations. This proves $R(X)+m\le2A(X)$.

For completeness, $\opt(X)\le\rot(X)$ even when rotations far from
the current search are allowed. An ordinary search exposes its path.
A rotation before a connected execution can be postponed at a total
increase of at most one exposed key. If the two rotated nodes are
exposed, change the initial exposed shape. If just the upper node is
exposed, refine the hole at the other node on both sides of the
exposure, paying one. If the edge lies inside a hole, carry the
rotation through that hole and apply induction to the remaining
execution. Working backwards through a rotation execution proves the
inequality. The construction with the canonical tree gives the other
comparison $\rot(X)+m\le2\opt(X)$.

A pointer starts at the root. One instruction descends left or right,
ascends, rotates the current subtree in either direction while keeping
the pointer at its new root, or visits a specified key at the current
node. An illegal operation fails. To execute an action, follow the
search path, visit $q$ and return to the root, using at most $2c-1$
instructions. Transform the exposed tree to a right chain and reverse
the corresponding transformation of the output shape. Each direction
uses at most $3(c-1)$ instructions. To see this, first transform the
right subtree, paying a descent and ascent if it is exposed. To push
the left subtree onto the resulting chain, rotate its root up, process
its old right subtree on the right with a descent and ascent, and
process its left subtree. This costs at most three per exposed key
on the left. No move enters a hole. Every transformation returns
to its starting position and is reversible. Thus
$P(X)+7m\le8A(X)$.

\begin{proof}[Proof of Theorem~\ref{thm:online}]
Choose the action and the corresponding programs once at each
transition. The two programs need agree only on the requested key and
the output tree. Concatenation gives exactly the requested visits and
returns the pointer to the root of the policy's tree. In particular
appending a suffix appends the program starting at the old state.
Use~\eqref{eq:material} and Theorem~\ref{thm:main}. The last two
bounds follow from
$R+103m\le2(A+51m)$ and $P+415m\le8(A+51m)$, respectively.
\end{proof}

%% file: sections/formal.tex
\section{The formal proof}\label{sec:lean}
The source of the formal proof is available at
\begin{center}
\url{https://github.com/shijc25/greedy-bst-triple-log}
\end{center}
The links below point to the \href{\repo/tree/v1.0.0}{verified Lean sources}
at tag \texttt{v1.0.0}. The development uses Lean 4.36.0 and Mathlib
v4.36.0. Keys have type \texttt{Fin n}. A sequence is a finite
list, so the online statement quantifies over all continuations of each
prefix. The two possible arguments of the logarithmic factor are
\texttt{distinctKeys xs} and \texttt{n}, and \texttt{triple} is exactly
$L_3$. In the geometric representation days are indexed from zero and
a mark on day $i$ receives timestamp $i+1$. Thus the first positive
timestamp is distinct from the initial timestamp at the root.

\medskip
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Argument & Selected declarations in the formal proof\\
\midrule
Section~\ref{sec:model}, records and compression &
\source{Model}{184}{row}, \source{History}{873}{cheap}\\
Section~\ref{sec:cells}, comparison tree &
\source{Pieces}{917}{realize}, \source{Atlas}{406}{occupied\_count}\\
Section~\ref{sec:board}, exceptions &
\source{Layers}{927}{rejected}, \source{Layers}{1059}{diagram}\\
Section~\ref{sec:ds}, sequence bounds &
\source{Alternation}{432}{flat\_ds\_tower}, \source{Alternation}{797}{sight\_ds\_tower}\\
Section~\ref{sec:first}, first visits &
\source{Order}{445}{obstruction}, \source{FirstVisits}{697}{columns},
\source{FirstVisits}{786}{rows}\\
Section~\ref{sec:scales}, comparison of scales &
\source{Scales}{464}{Trail.move}, \source{Counting}{886}{Skua.cost}, \source{Windows}{525}{both}\\
Section~\ref{sec:assembly}, summation &
\source{Geometry}{231}{board}, \source{Geometry}{287}{factor}, \source{Geometry}{322}{selected}\\
Theorem~\ref{thm:main} &
\source{Geometry}{363}{geometric}, \source{Geometry}{376}{alphabet}\\
Section~\ref{sec:online}, policy and cost transfers &
\source{Realization}{1198}{implements\_greedy}, \source{Rotations}{636}{costs}\\
Theorem~\ref{thm:online} &
\source{Result}{69}{greedy\_online\_triple}\\
\bottomrule
\end{tabular*}

\medskip
The last declaration places the existential quantifiers for the policy
and controller \emph{outside} the quantifier for the input sequence.
The instruction bound concerns the resulting scripts. The construction
uses noncomputable choices. The repository includes a
\href{\repo/blob/v1.0.0/docs/proof-map.json}{more detailed index}.

To locate the offline benchmark, start with \source{Model}{151}{Valid}
and the definition of \texttt{opt} in the same file. In particular, an
input tree in Theorem~\ref{thm:main} does not occur as a parameter of
\texttt{opt}. For the rotation benchmark see
\source{Rotations}{348}{postpone}. The separate projections
\href{\repo/blob/v1.0.0/Greedy.lean\#L21}{\texttt{greedy\_connected\_triple}},
\href{\repo/blob/v1.0.0/Greedy.lean\#L32}{\texttt{greedy\_rotation\_triple}}
and \source{Result}{82}{greedy\_pointer\_triple} allow each cost
convention to be read without unfolding the other two.

\paragraph{Verification.}
From the repository root, with Elan installed, run
\begin{verbatim}
lake exe cache get
lake build Greedy
lake env lean Greedy.lean
lake env leanchecker --fresh Greedy
\end{verbatim}
The root file prints the axioms used by the two geometric estimates,
the joint theorem and its three cost projections. The only axioms
reported are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\paragraph{Acknowledgments.}
The formalization adapts rotation definitions from the
\href{https://github.com/lefttosolve2/open-math-agents/blob/7badbb0af23032b2d45eea5b86b2b899994cfb08/statements/wpc-dynamic-optimality.lean}{Left to Solve statement of dynamic optimality}
credited to \texttt{@RiverMint78}. Under the author's direction, OpenAI
ChatGPT and Codex contributed substantially to finding and checking
arguments, developing and debugging the Lean proof, and preparing the
manuscript.